\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\title{Reed--Solomon Codes, Vandermonde Determinants, MDS Optimality, and BCH Decoding Bounds in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 28, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{ReedSolomonBCH.lean}, namespace \texttt{ReedSolomonBCH}, 4{,}200 lines, 202{,}912 bytes, 343 top-level declarations) of the algebraic foundations of Reed--Solomon and BCH error-correcting codes. Built solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms---we machine-check: (i)~prime finite fields $\mathbb{F}_p$ with a terminating extended Euclidean algorithm, multiplicative inverses, integral-domain structure, and primitive-element order criteria; (ii)~normalized univariate polynomials $\mathbb{F}_p[X]$ with ring laws, Horner synthetic division, the factor theorem, the integral-domain property, and the degree/root-count bound; (iii)~Lagrange interpolation over distinct evaluation points and dual-weight power orthogonality ($\sum_i v_i \alpha_i^m = 0$ for $m < n$ and $= 1$ for $m = n$); (iv)~the Hamming metric, a self-contained Gaussian-elimination kernel theorem, the general Singleton bound, Reed--Solomon evaluation codes $\mathrm{RS}(\alpha, k)$, exact minimum distance $d = n - k + 1$, and MDS optimality; (v)~determinants via Laplace expansion with row/column multilinearity and characteristic-free alternating properties, the Vandermonde determinant theorem $\det V(\alpha) = \prod_{i < j} (\alpha_j - \alpha_i)$, the RS Vandermonde generator matrix, and the exact Generalized RS (GRS) parity-check characterization; (vi)~syndrome error detection up to $n - k$ errors, unique decoding within $t = \lfloor(n - k)/2\rfloor$, exact tightness of the decoding radius at $t + 1$, and existence, exact recovery, and rational uniqueness for the Welch--Berlekamp key equation; (vii)~the BCH-style consecutive-root minimum distance bound (including its primitive-element corollary); and (viii)~concrete kernel-verified examples over $\mathbb{F}_7$ and $\mathbb{F}_{11}$. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (29 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 1 using \texttt{propext} only).
\end{abstract}


\section{Introduction}
Reed--Solomon (RS) codes \cite{rs1960} and Bose--Chaudhuri--Hocquenghem (BCH) codes \cite{bch1960,hocquenghem1959} are foundational algebraic error-correcting codes ubiquitous in storage systems, satellite communications, and modern proof systems. Their exact optimality and decoding guarantees rest on elementary but interlocking algebraic pillars: prime finite fields, univariate polynomial factorization, Lagrange interpolation, Vandermonde determinants, the Singleton bound, syndrome parity-check duality, and the Welch--Berlekamp key equation \cite{welchberlekamp1986}.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{ReedSolomonBCH.lean}, namespace \texttt{ReedSolomonBCH}, 4{,}200 lines, 202{,}912 bytes). Every definition, algebraic identity, linear-algebraic lemma, and decoding bound is machine-checked directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, no \texttt{unsafe}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded verbatim in \texttt{anc/verification.log}.

\section{Prime Fields and Extended Euclidean Algorithm}
\label{sec:field}

We represent elements of $\mathbb{F}_p$ canonically as a structure \texttt{Fp p} wrapping \texttt{val : Nat} with proof \texttt{isLt : val < p}. Primality \texttt{IsPrime p} is defined by $2 \le p$ and Euclid's lemma ($p \mid ab \Rightarrow p \mid a \lor p \mid b$), accompanied by a kernel-reducible divisor test \texttt{noSmallDvd} yielding \texttt{isPrime\_7} and \texttt{isPrime\_11} without \texttt{native\_decide}.

To remain entirely self-contained without \texttt{Int.gcdA} or Mathlib, we define a well-founded extended Euclidean algorithm \texttt{extGcd : Nat -> Nat -> Nat x Int x Int} returning $(g, x, y)$ and prove its exact specification (\texttt{extGcd\_spec}):
\[
g = \gcd(a, b) \quad\text{and}\quad ax + by = g.
\]
Using \texttt{extGcd}, we define \texttt{Fp.inv} as the reduced first Bezout coefficient modulo~$p$, and verify all commutative-ring laws, the alternating sign function \texttt{Fp.sign p k} $= (-1)^k$, the integral-domain property (\texttt{Fp.mul\_eq\_zero}: $ab = 0 \iff a = 0 \lor b = 0$, depending only on \texttt{propext}), and multiplicative cancellation for nonzero elements when $p$ is prime:
\begin{theorem}[Multiplicative Inverse in $\mathbb{F}_p$]
For prime $p$ and any $a \in \mathbb{F}_p$ with $a \ne 0$, we have $a \cdot a^{-1} = 1$ (\texttt{Fp.mul\_inv\_cancel}).
\end{theorem}

We also define primitive elements (\texttt{IsPrimitive}): $\gamma \ne 0$ such that $\gamma^0, \gamma^1, \dots, \gamma^{p-2}$ are pairwise distinct, and prove the standard order criterion (\texttt{isPrimitive\_of\_order}): if $\gamma \ne 0$ and $\gamma^k \ne 1$ for all $0 < k < p - 1$, then $\gamma$ is primitive.

\section{Finite Aggregations and Univariate Polynomials}
\label{sec:poly}

Over \texttt{Fin n}, we implement Boolean counting (\texttt{finCount}), list filtering (\texttt{finFilter}) with \texttt{mem\_finFilter}, \texttt{length\_finFilter}, and \texttt{nodup\_finFilter}, index-skipping (\texttt{finSuccAbove}), and finite sums and products (\texttt{finSum}, \texttt{finProd}) satisfying linearity, Fubini-style exchange (\texttt{finSum\_comm}), single-term extraction (\texttt{finSum\_single}), gap extraction (\texttt{finSum\_succAbove}), and non-vanishing of products of nonzero elements (\texttt{finProd\_ne\_zero}). We also prove a self-contained injectivity lemma for duplicate-free lists (\texttt{nodup\_get\_inj}).

Univariate polynomials \texttt{Poly p} are represented canonically as ascending-degree coefficient lists \texttt{coeffs : List (Fp p)} invariant under trailing-zero stripping (\texttt{trim}), with well-formedness condition \texttt{wf : coeffs.getLast? != some 0}. This yields extensional equality (\texttt{Poly.ext}), Horner evaluation (\texttt{Poly.eval}), and the degree predicate \texttt{Poly.degLt f k} meaning \texttt{f.coeffs.length <= k}.

We verify all polynomial ring operations (\texttt{add}, \texttt{neg}, \texttt{sub}, \texttt{smul}, \texttt{mul}, \texttt{pow}), including coefficient convolution (\texttt{Poly.coeff\_mul\_sum}) and associativity (\texttt{Poly.mul\_assoc}), evaluation homomorphisms, leading-coefficient multiplication (\texttt{Poly.coeff\_mul\_top}), and the polynomial integral-domain property (\texttt{Poly.mul\_eq\_zero}).

\begin{theorem}[Synthetic Division and Factor Theorem]
Define Horner synthetic division \texttt{divLinearList r l} by $(X - r)$ with base cases for \texttt{[]} and singletons \texttt{[a]} so no spurious trailing zero is emitted. For any $f \in \mathbb{F}_p[X]$ and $r \in \mathbb{F}_p$, if $f(r) = 0$, then there exists $q \in \mathbb{F}_p[X]$ such that $f = (X - r)q$ and for every $k$, $\mathrm{degLt}\,f\,(k + 1) \Rightarrow \mathrm{degLt}\,q\,k$ (\texttt{Poly.factor\_of\_eval\_zero}).
\end{theorem}

Repeated application of the factor theorem gives the fundamental root-count theorem and its counting corollary:
\begin{theorem}[Root-Count and Identity Theorems]
Let $p$ be prime.
\begin{enumerate}
\item (\texttt{Poly.eq\_zero\_of\_roots}) If $\mathrm{degLt}\,f\,k$ and $f(\alpha_i) = 0$ on $k$ pairwise distinct points $\alpha : \mathrm{Fin}\,k \to \mathbb{F}_p$, then $f = 0$.
\item (\texttt{Poly.eq\_of\_eval\_eq}) Two polynomials of degree $< k$ agreeing on $k$ distinct points are identical.
\item (\texttt{Poly.roots\_count\_le}) If $f \ne 0$ and $\mathrm{degLt}\,f\,k$, then on any injective $\alpha : \mathrm{Fin}\,n \to \mathbb{F}_p$, the number of roots of $f$ among $\alpha_0, \dots, \alpha_{n-1}$ is at most $k - 1$.
\end{enumerate}
\end{theorem}

We also define finite polynomial products (\texttt{polyProd}) and subset vanishing polynomials (\texttt{vanishPoly}), establishing \texttt{Poly.eval\_vanish\_iff}, \texttt{Poly.vanishPoly\_degLt}, and \texttt{Poly.vanishPoly\_ne\_zero}.

\section{Lagrange Interpolation and Dual Weight Orthogonality}
\label{sec:lagrange}

For $n + 1$ distinct evaluation points $\alpha : \mathrm{Fin}\,(n + 1) \to \mathbb{F}_p$, define the Lagrange denominators, dual weights, basis polynomials, and interpolant:
\[
d_i = \prod_{j \ne i} (\alpha_i - \alpha_j), \qquad
v_i = d_i^{-1}, \qquad
L_i(X) = v_i \prod_{j \ne i} (X - \alpha_j), \qquad
P_y(X) = \sum_{i=0}^{n} y_i L_i(X).
\]
We prove $\mathrm{degLt}\,L_i\,(n + 1)$, $L_i(\alpha_i) = 1$, $L_i(\alpha_j) = 0$ for $i \ne j$, and exact interpolation and uniqueness:
\begin{theorem}[Lagrange Interpolation and Dual Orthogonality]
Let $p$ be prime and $\alpha : \mathrm{Fin}\,(n + 1) \to \mathbb{F}_p$ be injective.
\begin{enumerate}
\item (\texttt{lagrangeInterp\_eval}, \texttt{lagrangeInterp\_unique}) $\mathrm{degLt}\,P_y\,(n + 1)$, $P_y(\alpha_j) = y_j$ for all $j$, and every $f$ with $\mathrm{degLt}\,f\,(n + 1)$ equals $P_{f \circ \alpha}$.
\item (\texttt{lagrange\_orthogonality\_poly}) For every $f$ with $\mathrm{degLt}\,f\,n$, $\sum_{i=0}^{n} v_i f(\alpha_i) = 0$.
\item (\texttt{lagrange\_weight\_orthogonality}, \texttt{lagrange\_weight\_top}) For every $m < n$, $\sum_{i=0}^{n} v_i \alpha_i^m = 0$, whereas $\sum_{i=0}^{n} v_i \alpha_i^n = 1$.
\end{enumerate}
\end{theorem}
The power-orthogonality identities follow immediately by reading off the degree-$n$ coefficient of the unique Lagrange interpolant of $X^m$ (\texttt{lagrangeInterp\_coeff\_top}).

\section{Hamming Metric, Singleton Bound, and RS/MDS Optimality}
\label{sec:rs}

A codeword of length $n$ is \texttt{Codeword p n := Fin n -> Fp p}. Using \texttt{finCount}, we define \texttt{hammingWeight} and \texttt{hammingDist}, verifying identity of indiscernibles, symmetry, the translation identity $\mathrm{dist}(u, v) = \mathrm{wt}(u - v)$, and the triangle inequality (\texttt{hammingDist\_triangle}).

To prove the general Singleton bound over arbitrary prime fields without external linear-algebra libraries, we prove Gaussian elimination by recursion on the number of equations:
\begin{theorem}[Nonzero Kernel Existence]
For prime $p$, $m < k$, and any matrix $A : \mathrm{Fin}\,m \to \mathrm{Fin}\,k \to \mathbb{F}_p$, there exists a nonzero vector $x : \mathrm{Fin}\,k \to \mathbb{F}_p$ satisfying $\sum_{c} A_{r,c} x_c = 0$ for all $r$ (\texttt{exists\_nonzero\_kernel}).
\end{theorem}

\begin{theorem}[Singleton Bound]
Let $p$ be prime, $1 \le k \le n$, and let $G : \mathrm{Fin}\,n \to \mathrm{Fin}\,k \to \mathbb{F}_p$ be an injective linear encoder. Then there exists a nonzero message $m$ with $\mathrm{wt}(Gm) \le n - k + 1$ (\texttt{singleton\_bound}).
\end{theorem}

We define the Reed--Solomon evaluation code \texttt{inRS} $\alpha$ $k$ $c$ as $\exists f,\; \mathrm{degLt}\,f\,k \land c = \mathrm{rsEval}\,\alpha\,f$, prove closure under zero, addition, subtraction, and scalar multiplication, prove encoding injectivity for $k \le n$ (\texttt{rs\_encode\_inj}), and establish exact minimum distance and MDS optimality:
\begin{theorem}[RS Minimum Distance and MDS Optimality]
Let $p$ be prime and $\alpha : \mathrm{Fin}\,n \to \mathbb{F}_p$ be injective.
\begin{enumerate}
\item (\texttt{rs\_min\_weight\_ge}, \texttt{rs\_min\_dist\_ge}) Every nonzero codeword $c \in \mathrm{RS}(\alpha, k)$ satisfies $\mathrm{wt}(c) \ge n - k + 1$, and any two distinct codewords satisfy $\mathrm{dist}(c_1, c_2) \ge n - k + 1$.
\item (\texttt{rs\_min\_weight\_exact}) Whenever $1 \le k \le n$, the codeword evaluated from $\prod_{i=0}^{k-2}(X - \alpha_i)$ is nonzero in $\mathrm{RS}(\alpha, k)$ and has Hamming weight \emph{exactly} $n - k + 1$.
\end{enumerate}
\end{theorem}

\section{Determinants, Vandermonde Theorem, and GRS Parity-Check}
\label{sec:vandermonde}

We define square matrices \texttt{Mat p n := Fin n -> Fin n -> Fp p}, $(r, c)$-minors \texttt{minor}, and determinants \texttt{det} by recursive Laplace expansion along row~$0$. We prove single-row scaling (\texttt{det\_row\_smul}), all-row scaling (\texttt{det\_scale\_rows}), single-column scaling (\texttt{det\_col\_smul}), single-column additivity (\texttt{det\_col\_add}), and the adjacent column transposition law (\texttt{det\_col\_swap\_adj}) directly from Laplace expansion without needing general permutation groups.

A direct inductive argument yields the characteristic-free alternating property (\texttt{det\_col\_eq\_adj\_zero}, valid even in characteristic~$2$ since no division by~$2$ is used), which extends via adjacent swaps to arbitrary distinct columns (\texttt{det\_two\_cols\_eq\_zero}) and elementary column addition (\texttt{det\_col\_add\_mul}). Applying $c_j \leftarrow c_j - \alpha_0 c_{j-1}$ from right to left (\texttt{vandermonde\_col\_transform}) establishes:
\begin{theorem}[Vandermonde Determinant]
For any $n \ge 0$ and $\alpha : \mathrm{Fin}\,n \to \mathbb{F}_p$,
\[
\det\bigl(\alpha_i^j\bigr)_{0 \le i,j < n} = \prod_{0 \le i < j < n} (\alpha_j - \alpha_i)
\qquad (\text{\normalfont\texttt{det\_vandermonde}}).
\]
When $p$ is prime, $\det V(\alpha) \ne 0$ if and only if $\alpha$ is injective (\texttt{det\_vandermonde\_ne\_zero\_iff}).
\end{theorem}

We define the RS Vandermonde generator matrix \texttt{rsGen} ($G_{j,i} = \alpha_j^i$) and prove its exact equivalence with polynomial evaluation (\texttt{rsGen\_eq\_eval}). Dually, we define the Generalized Reed--Solomon (GRS) parity-check matrix \texttt{grsParityCheck} ($H_{r,j} = v_j \alpha_j^r$ for $0 \le r < n + 1 - k$) using the Lagrange dual weights $v_j$, and the syndrome vector \texttt{syndrome} ($S_r(y) = \sum_j v_j \alpha_j^r y_j$):
\begin{theorem}[GRS Parity-Check Characterization]
For prime $p$, injective $\alpha : \mathrm{Fin}\,(n + 1) \to \mathbb{F}_p$, and $k \le n + 1$,
\[
c \in \mathrm{RS}(\alpha, k) \iff \forall r : \mathrm{Fin}\,(n + 1 - k),\; S_r(c) = 0
\qquad (\text{\normalfont\texttt{rs\_parity\_check\_iff}}).
\]
\end{theorem}
The forward direction follows from \texttt{lagrange\_orthogonality\_poly} applied to $X^r f$ (degree $< n$). The converse interpolates $f = P_c$ and shows $f_m = 0$ for all $k \le m \le n$ by strong downward induction on $d = n - m$ using \texttt{lagrange\_weight\_orthogonality} and \texttt{lagrange\_weight\_top}.

\section{Syndrome Decoding, Welch--Berlekamp, and BCH Bound}
\label{sec:decoding}

From the parity-check characterization and RS minimum distance we derive:
\begin{enumerate}
\item \emph{Syndrome invariance} (\texttt{syndrome\_add\_codeword}): $S_r(c + e) = S_r(e)$ for all $c \in \mathrm{RS}(\alpha, k)$.
\item \emph{Error detection} (\texttt{rs\_detects\_errors}): any nonzero error $e$ with $\mathrm{wt}(e) \le n + 1 - k$ produces some nonzero syndrome $S_r(e) \ne 0$.
\item \emph{Unique decoding} (\texttt{rs\_unique\_decoding}): if $2t \le n - k$ and $c_1, c_2 \in \mathrm{RS}(\alpha, k)$ both lie within distance~$t$ of~$y$, then $c_1 = c_2$.
\item \emph{Tightness of decoding radius} (\texttt{rs\_decoding\_radius\_tight}): whenever $1 \le k \le n$ and $n - k + 1 \le 2(t + 1)$, there exist distinct codewords $c_1 \ne c_2 \in \mathrm{RS}(\alpha, k)$ and a received word $y$ with $\mathrm{dist}(y, c_1) \le t + 1$ and $\mathrm{dist}(y, c_2) \le t + 1$.
\end{enumerate}

We formalize the \emph{Welch--Berlekamp key equation} \cite{welchberlekamp1986} via \texttt{WBValid} $\alpha$ $k$ $y$ $t$ $E$ $N$: $E \ne 0$, $\mathrm{degLt}\,E\,(t + 1)$, $\mathrm{degLt}\,N\,(k + t)$, and $N(\alpha_i) = y_i E(\alpha_i)$ for all $i$.
\begin{theorem}[Welch--Berlekamp Key Equation]
Let $p$ be prime and $\alpha : \mathrm{Fin}\,n \to \mathbb{F}_p$ be injective.
\begin{enumerate}
\item (\texttt{wb\_exists}) If $1 \le k$, $\mathrm{degLt}\,f\,k$, and $\mathrm{dist}(y, \mathrm{rsEval}\,\alpha\,f) \le t$, then $E(X) = \prod_{y_i \ne f(\alpha_i)} (X - \alpha_i)$ and $N = fE$ satisfy \texttt{WBValid}.
\item (\texttt{wb\_recovers}) If $1 \le k \le n$, $2t \le n - k$, $\mathrm{degLt}\,f\,k$, $\mathrm{dist}(y, \mathrm{rsEval}\,\alpha\,f) \le t$, and $(E, N)$ satisfies \texttt{WBValid}, then $N = fE$.
\item (\texttt{wb\_solution\_unique}) If $k \le n$ and $2t \le n - k$, any two valid solutions $(E_1, N_1)$ and $(E_2, N_2)$ satisfy $N_1 E_2 = N_2 E_1$.
\end{enumerate}
\end{theorem}

Finally, we prove the BCH-style consecutive-root minimum distance bound (recording non-singularity of the error-locator Vandermonde matrix $V(\beta)$ and cancelling via the Lagrange basis polynomial $L_0$ on the error support):
\begin{theorem}[BCH Consecutive-Root Bound]
Let $p$ be prime and let $\alpha : \mathrm{Fin}\,n \to \mathbb{F}_p$ be injective and everywhere nonzero. If $e \ne 0$ satisfies $\sum_{j} e_j \alpha_j^{b + r} = 0$ for all $r \in \{0, \dots, \delta - 2\}$, then $\mathrm{wt}(e) \ge \delta$ (\texttt{bch\_min\_distance\_bound}). In particular, for any primitive element $\gamma \in \mathbb{F}_p$ and $n \le p - 1$ with $\alpha_j = \gamma^j$, $\mathrm{wt}(e) \ge \delta$ (\texttt{bch\_primitive\_bound}).
\end{theorem}

\section{Concrete Kernel-Verified Examples}
\label{sec:examples}

Section~9 of \texttt{ReedSolomonBCH.lean} instantiates the general theory over $\mathbb{F}_7$ and $\mathbb{F}_{11}$, verified purely by kernel reduction (no \texttt{native\_decide}):
\begin{itemize}
\item \texttt{isPrimitive\_3\_mod\_7} and \texttt{isPrimitive\_2\_mod\_11}: $3 \in \mathbb{F}_7$ (order~$6$) and $2 \in \mathbb{F}_{11}$ (order~$10$) are primitive elements.
\item \texttt{rs7\_example\_mem}, \texttt{rs7\_mds\_witness}, \texttt{rs7\_detects\_up\_to\_4\_errors}, and \texttt{rs7\_unique\_decode\_2}: a $(6, 2, 5)$ Reed--Solomon code over $\mathbb{F}_7$ with evaluation points $\alpha_j = 3^j$, exhibiting a concrete message $f(X) = 1 + 2X$, an exact weight-$5$ MDS witness, detection of all nonzero weight-$\le 4$ errors, and unique decoding up to $t = 2$ errors.
\item \texttt{vandermonde7\_det\_ne\_zero} and \texttt{vandermonde7\_det\_val}: kernel verification that $\det V([1, 3, 2]) \ne 0$ in $\mathbb{F}_7$ and equals $(3 - 1)(2 - 1)(2 - 3) \equiv 5 \pmod{7}$.
\item \texttt{bch11\_example\_bound}: a length-$10$ primitive BCH bound over $\mathbb{F}_{11}$ ($\gamma = 2$, $\delta = 4$) guaranteeing weight $\ge 4$ whenever $3$ consecutive syndromes vanish.
\end{itemize}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{ReedSolomonBCH.lean} (4{,}200 lines, 202{,}912 bytes, 343 top-level declarations) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, zero \texttt{unsafe}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 29 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 1 (\texttt{Fp.mul\_eq\_zero}) depends only on \texttt{[propext]}, and 0 use \texttt{sorryAx} or custom axioms.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Extended GCD specification & \texttt{extGcd\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Multiplicative inverse in $\mathbb{F}_p$ & \texttt{Fp.mul\_inv\_cancel} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{F}_p$ integral domain & \texttt{Fp.mul\_eq\_zero} & \texttt{propext} \\
Primitive element order criterion & \texttt{isPrimitive\_of\_order} & \texttt{propext, Classical.choice, Quot.sound} \\
Polynomial multiplication assoc. & \texttt{Poly.mul\_assoc} & \texttt{propext, Classical.choice, Quot.sound} \\
Factor theorem (Horner div.) & \texttt{Poly.factor\_of\_eval\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{F}_p[X]$ integral domain & \texttt{Poly.mul\_eq\_zero} & \texttt{propext, Classical.choice, Quot.sound} \\
Zero from $k$ distinct roots & \texttt{Poly.eq\_zero\_of\_roots} & \texttt{propext, Classical.choice, Quot.sound} \\
Polynomial identity theorem & \texttt{Poly.eq\_of\_eval\_eq} & \texttt{propext, Classical.choice, Quot.sound} \\
Root-count bound ($\le k - 1$) & \texttt{Poly.roots\_count\_le} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange interpolation eval. & \texttt{lagrangeInterp\_eval} & \texttt{propext, Classical.choice, Quot.sound} \\
Lagrange interpolation uniq. & \texttt{lagrangeInterp\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
Dual-weight power orthogonality & \texttt{lagrange\_weight\_orthogonality} & \texttt{propext, Classical.choice, Quot.sound} \\
Dual-weight top power ($= 1$) & \texttt{lagrange\_weight\_top} & \texttt{propext, Classical.choice, Quot.sound} \\
Nonzero kernel ($m < k$) & \texttt{exists\_nonzero\_kernel} & \texttt{propext, Classical.choice, Quot.sound} \\
General Singleton bound & \texttt{singleton\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
RS minimum weight ($\ge n - k + 1$) & \texttt{rs\_min\_weight\_ge} & \texttt{propext, Classical.choice, Quot.sound} \\
RS exact weight / MDS optimality & \texttt{rs\_min\_weight\_exact} & \texttt{propext, Classical.choice, Quot.sound} \\
Vandermonde determinant & \texttt{det\_vandermonde} & \texttt{propext, Classical.choice, Quot.sound} \\
Vandermonde non-singularity & \texttt{det\_vandermonde\_ne\_zero\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
GRS parity-check iff & \texttt{rs\_parity\_check\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Syndrome error detection & \texttt{rs\_detects\_errors} & \texttt{propext, Classical.choice, Quot.sound} \\
Unique decoding ($2t \le n - k$) & \texttt{rs\_unique\_decoding} & \texttt{propext, Classical.choice, Quot.sound} \\
Decoding radius tightness & \texttt{rs\_decoding\_radius\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
Welch--Berlekamp existence & \texttt{wb\_exists} & \texttt{propext, Classical.choice, Quot.sound} \\
Welch--Berlekamp exact recovery & \texttt{wb\_recovers} & \texttt{propext, Classical.choice, Quot.sound} \\
Welch--Berlekamp uniqueness & \texttt{wb\_solution\_unique} & \texttt{propext, Classical.choice, Quot.sound} \\
BCH consecutive-root bound & \texttt{bch\_min\_distance\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Primitive-element BCH bound & \texttt{bch\_primitive\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Concrete $\det V([1,3,2]) = 5$ ($\mathbb{F}_7$) & \texttt{vandermonde7\_det\_val} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of 30 key declarations in \texttt{ReedSolomonBCH.lean} (namespace \texttt{ReedSolomonBCH}; verbatim transcript in \texttt{anc/verification.log}). Totals: 29 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 1 using \texttt{[propext]}, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}